\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}

\title[Vanishing group Lehmer gaps]{Vanishing Lehmer gaps in torsion-free groups}
\author{Sihan Chen}
\subjclass[2020]{Primary 37A35, 46L10. Secondary 11R06, 20F16.}
\keywords{Group Lehmer constants, Fuglede--Kadison determinant, algebraic entropy, torsion-free amenable groups, Mahler measure}
\hypersetup{pdftitle={Vanishing Lehmer gaps in torsion-free groups},pdfauthor={Sihan Chen}}

\begin{document}

\begin{abstract}
We answer Chung and Thom's entropy gap question for torsion-free
amenable groups in the negative. For each prime \(p\) we construct
a three-generated, torsion-free, residually \(p\) solvable group
\(\Gamma_p\). On this fixed group there are connected principal
actions with positive entropies tending to zero. The defining group-ring elements have three
terms with coefficients \(1\) or \(-1\) and logarithmic
Fuglede--Kadison determinants asymptotic to \(\sqrt{\pi/24}\,p^{-r/2}\).
The same construction gives all four of L\"uck's group Lehmer
constants equal to one for \(\Gamma_p\), Grigorchuk's torsion-free
group of intermediate growth, the infinite braid group
\(B_\infty\), and Brin's braided Thompson group \(BV\).
The determinant calculation comes from a cyclic weighted shift over
a finite-index abelian subgroup. For the amenable examples every
entropy in \([0,\infty]\) occurs on the infinite torus, with a
Bernoulli Haar action at every positive entropy.
\end{abstract}

\maketitle

\noindent\textit{Note on related work.}
Time constraints limited the scope and depth of the literature search.
Readers who identify substantial overlap with their own publicly
available manuscripts are invited to contact the author at
\href{mailto:3565586261@qq.com}{\nolinkurl{3565586261@qq.com}}.

\section{Introduction}

For a countable discrete amenable group \(G\) and a countable
left \(\Z G\)-module \(M\), let \(\rho_G(M)\) be the entropy of the
algebraic action of \(G\) on the compact Pontryagin dual \(\widehat M\).
The topological and Haar measure entropies agree
\cite[Section~3]{ChungThom}.
Chung and Thom asked \cite[Question~4.7]{ChungThom} whether
for each torsion-free amenable \(G\) there is a constant
\(c_G>0\) with \(\rho_G(M)>c_G\) whenever \(\rho_G(M)>0\).
For \(G=\Z\) the question is equivalent to the classical
Lehmer problem \cite{Lehmer,ChungThom}.

L\"uck formulated a system of Lehmer gap questions for integral
group-ring matrices of arbitrary groups
\cite[Problems~3.3 and~12.1]{Luck}.
For \(f\in\Z G\), write \(r_f\) for right multiplication on
\(\ell^2(G)\) and \(\Delta_G(f)\) for its Fuglede--Kadison
determinant with respect to the canonical group trace.
A weak isomorphism is an injective operator with dense image.
In L\"uck's notation \(\Lambda(G)\) is the infimum of the
determinants strictly greater than one over all integral
group-ring matrices. The superscript \(w\) restricts the
infimum to square matrices inducing weak isomorphisms.
The subscript \(1\) restricts it to scalar elements.
In particular, the four constants are bounded above
by \(\Lambda_1^w(G)\) and below by \(1\), using the
extended-real convention for the infima.

For each \(f\in\Z G\), let
\[
                         X_f=\widehat{\Z G/\Z G f}.
\]
When \(G\) is countable amenable and \(r_f\) is a weak isomorphism,
Li and Thom's entropy--determinant theorem gives
\begin{equation}\label{eq:li-thom}
          \rho_G(\Z G/\Z Gf)=\log\Delta_G(f).
\end{equation}
We use the scalar case of their theorem
\cite[Theorem~1.2]{LiThom}. Inversion of the group index
conjugates right convolution by \(f\) to left convolution
by \(f^*\). The determinant and the weak-isomorphism
property are preserved by taking the adjoint.

\begin{theorem}[A fixed group with no positive gap]\label{thm:fixed}
For every prime \(p\) there exists a three-generated torsion-free
solvable group \(\Gamma_p\) of derived length at most three that
is residually \(p\). There are elements \(b,t_r\in\Gamma_p\),
with \(b\) independent of \(r\geq1\), for which
\[
     f_r=1-t_r+bt_r
\]
induces a weak isomorphism. Its determinant satisfies
\begin{equation}\label{eq:fixed-limit}
    \log\Delta_{\Gamma_p}(f_r)>0,\qquad
    \lim_{r\to\infty}p^{r/2}\log\Delta_{\Gamma_p}(f_r)
         =\sqrt{\frac{\pi}{24}}.
\end{equation}
The underlying compact group of each \(X_{f_r}\) is isomorphic to
\(\T^\N\), and the Haar action is Bernoulli. In particular the
entropies of these connected principal actions give a negative
answer to Chung and Thom's Question~4.7. All four of L\"uck's
Lehmer constants of \(\Gamma_p\) equal one.
\end{theorem}

\begin{theorem}[Classical examples]\label{thm:classical}
All four group Lehmer constants equal one for Grigorchuk's
torsion-free group of intermediate growth
\(\widetilde{\mathfrak G}\), the infinite braid group \(B_\infty\),
and Brin's finitely presented torsion-free braided Thompson
group \(BV\). For each of these groups, scalar weak isomorphisms
with three coefficients in \(\{1,-1\}\) witness the conclusion.
\end{theorem}

\begin{theorem}[Connected entropy range]\label{thm:range}
For \(G=\Gamma_p\) and for \(G=\widetilde{\mathfrak G}\), the
entropies of principal algebraic actions on \(\T^\N\) are dense
in \([0,\infty)\). Every \(h\in[0,\infty]\) is realized by an
algebraic action on this torus that is mixing of all orders
with respect to Haar measure. For \(h>0\) the action may be
chosen to be Bernoulli.
\end{theorem}

The calculation is made on a group \(H_n\) with a normal abelian
subgroup of index \(n\). The finite-index Fourier representation
gives a matrix symbol whose determinant is linear in the
torus coordinate from the central element \(t^n\). Integrating
that coordinate gives the exact expectation of the positive
part of a centered sum of \(n\) independent logarithms, divided
by \(n\). We then realize this calculation for unbounded \(n\)
inside a fixed group. The group \(H_n\) also has an explicit
Laurent module presentation for the principal action, which
gives connectedness and supplies the entropy range application.

Deninger's work relates Fuglede--Kadison determinants in
crossed products to Mahler measures and Lyapunov exponents
\cite[Theorem~6]{Deninger}. The weighted-shift formula there applies
on almost every finite ergodic orbit of the periodic action
considered here. We give the direct finite-index calculation, including
its integrability, to exhibit the small positive determinants
and their asymptotics. Dasbach and Lal\'in studied
Mahler measures under changes of the underlying group
\cite{DasbachLalin}. Ben Aribi obtained upper bounds on group
Lehmer constants using free-group and three-manifold examples
\cite{BenAribi}. Miles and Bj\"orklund obtained entropy range
theorems using arbitrarily large finite normal subgroups
\cite[Theorem~4.1]{MilesBjorklund}. The group embeddings below
give a different source of small positive values for connected
actions of torsion-free amenable groups.
Kammeyer's determinant-approximation counterexample
\cite{Kammeyer} concerns one fixed element of the Heisenberg
group and its images in finite quotients. The preprint
\cite{DetConjecture} concerns the lower bound at one for
unrestricted integral group-ring matrices.

\section{The periodic determinant}\label{sec:det}

For \(n\geq2\), let \(A_n\) be the free abelian group on
\(x_0,\ldots,x_{n-1}\), and define
\begin{equation}\label{eq:block-group}
 H_n=A_n\rtimes\langle t\rangle,\qquad
     t x_j t^{-1}=x_{j+1},\qquad F_n=1-(1-x_0)t .
\end{equation}
Indices are read modulo \(n\), and \(\langle t\rangle\cong\Z\).
The subgroup \(K_n=A_n\times\langle t^n\rangle\) is free abelian
of rank \(n+1\) and has index \(n\) in \(H_n\).

\begin{proposition}\label{prop:det}
Let \(Z_1,\ldots,Z_n\) be independent Haar variables on the
unit circle and put
\[
     Y_j=\log|1-Z_j|,\qquad S_n=Y_1+\cdots+Y_n .
\]
Then \(r_{F_n}\) is a weak isomorphism of determinant class and
\begin{equation}\label{eq:exact-det}
  \log\Delta_{H_n}(F_n)=\frac{1}{n}\E[(S_n)^+]
                       =\frac{1}{2n}\E|S_n|,
      \qquad x^+=\max(0,x).
\end{equation}
In particular,
\begin{equation}\label{eq:asymptotic}
  0<\log\Delta_{H_n}(F_n)\leq \frac{\pi}{2\sqrt{12n}},
     \qquad
  \lim_{n\to\infty}\sqrt{n}\log\Delta_{H_n}(F_n)
       =\sqrt{\frac{\pi}{24}}.
\end{equation}
\end{proposition}

\begin{proof}
Write \(\Z H_n\) as a free left \(\Z K_n\)-module with
basis \(1,t,\ldots,t^{n-1}\). Right multiplication by
\((1-x_0)t\) sends \(t^j\) to \((1-x_j)t^{j+1}\), using
the defining conjugation rule of \(H_n\). At the last
index \(t^n\) enters the coefficient of the first basis
element. Apply Fourier transform on \(K_n\), writing
\(z_j\) for the dual coordinate of \(x_j\) and \(u\) for
that of \(t^n\). With fiber basis \(e_0,\ldots,e_{n-1}\),
the shift \(W=W(z,u)\) acts by
\[
 W e_j=(1-z_j)e_{j+1}\quad (j<n-1),\qquad
 W e_{n-1}=u(1-z_{n-1})e_0.
\]
Thus \(r_{F_n}\) is represented by \(I-W\).
In the ordinary determinant expansion only the diagonal
term and the full cycle can contribute. Their signs give
\begin{equation}\label{eq:symbol}
     \det(I-W(z,u))=1-u P(z),\qquad
     P(z)=\prod_{j=0}^{n-1}(1-z_j).
\end{equation}
For each \(z\), the right side vanishes for at most one
value of \(u\). The matrix and its adjoint are therefore
invertible almost everywhere, and the corresponding
operators have trivial kernels. This proves the weak
isomorphism assertion.

For a bounded operator in the right group von Neumann algebra,
each diagonal vector state at a coset representative
\(t^j\) equals the vector state at the identity, since the
operator commutes with left translations. Under the Fourier
decomposition the mean of these \(n\) vector states is the
integral of the ordinary matrix trace divided by \(n\).
This applies to bounded functions of \(|r_{F_n}|\) by the
spectral calculus.

For fixed \(z\), Jensen's formula in \(u\) gives
\[
     \int_{\T}\log|1-uP(z)|\,dm_{\T}(u)=\log^+|P(z)|,
\]
where \(m_{\T}\) is Haar probability and \(\log^+0=0\).
The positive part of the integrand is bounded by
\(\log(1+2^n)\), and the displayed integral is nonnegative.
The integral of the negative part in \(u\) is therefore
bounded by the same constant, uniformly in \(z\). Hence
\(\log|\det(I-W)|\) is integrable. To check integrability
for the determinant defined using singular values, let
\(s_1,\ldots,s_n\) be the singular values of \(I-W\).
They are bounded above uniformly. Almost everywhere they
are positive and
\(\sum_j\log s_j=\log|\det(I-W)|\).
The sum of their positive logarithmic parts is bounded,
so the sum of their negative logarithmic parts is
integrable as well. Truncating the singular-value logarithms
in the trace and taking limits now gives
\begin{equation}\label{eq:integral}
   \log\Delta_{H_n}(F_n)
    =\frac1n\int_{\T^{n+1}}\log|1-uP(z)|\,dm(z,u)
    =\frac1n\E[(S_n)^+] .
\end{equation}

Each \(Y_j\) has mean zero by Jensen's formula. Its
variance is \(\sigma^2=\pi^2/12\). The \(L^2\) Fourier
expansion in the angular variable is
\[
     \log|1-e^{\mathrm{i}\theta}|
                       =-\sum_{k\geq1}\frac{\cos(k\theta)}{k}.
\]
For \(0<a<1\) the logarithm with \(e^{\mathrm{i}\theta}\)
replaced by \(a e^{\mathrm{i}\theta}\) has the coefficients
\(-a^k/k\), which converge in the square-summable norm
as \(a\uparrow1\). Pointwise convergence off \(\theta=0\)
identifies the \(L^2\) limit. Parseval's identity then gives
\(\sigma^2=\tfrac12\sum_{k\geq1}k^{-2}=\pi^2/12\).
Since \(\E S_n=0\), its expected positive part is half
its expected absolute value. The probability that all
\(Z_j\) lie in an arc about \(-1\) on which \(|1-Z_j|>1\)
is positive. This proves strict positivity in
\eqref{eq:asymptotic}. Cauchy--Schwarz gives
\(\E|S_n|\leq\sigma\sqrt n\).

Finally \(S_n/\sqrt n\) converges in law to a centered
normal variable of variance \(\sigma^2\). Its second
moments are uniformly bounded, so the positive parts
are uniformly integrable. Their expectations converge
to \(\sigma/\sqrt{2\pi}=\sqrt{\pi/24}\). Substitution
into \eqref{eq:exact-det} proves the limit.
\end{proof}

\begin{lemma}[Passage to an overgroup]\label{lem:overgroup}
If \(H\leq G\) and \(f\in\Z H\), weak isomorphism of
\(r_f\) and its Fuglede--Kadison determinant agree in \(H\)
and \(G\). Consequently, if \(G\) contains copies of \(H_n\)
for unbounded \(n\), then
\[
             \Lambda(G)=\Lambda^w(G)=
             \Lambda_1(G)=\Lambda_1^w(G)=1.
\]
\end{lemma}

\begin{proof}
Each subspace \(\ell^2(sH)\), for a representative \(s\)
of a left coset of \(H\), reduces \(r_f\) and carries a copy
of the right convolution on \(H\). This proves the assertion
about kernels and dense range. The spectral distribution of
\(|r_f|\) for the canonical trace is measured at the identity,
which lies in the copy for \(H\). Thus the distributions
and hence the determinants agree. This is the scalar version
of subgroup induction for the determinant
\cite[Lemma~5.1]{Luck}. Now use the elements \(F_n\) of
Proposition~\ref{prop:det} in the chosen overgroup. Their
determinants are strictly above one and converge to one,
and they qualify for \(\Lambda_1^w(G)\).
\end{proof}

\begin{corollary}[Optimal support size]\label{cor:support}
For a torsion-free group, any positive log determinant
strictly less than \(\log 2\) of a scalar weak isomorphism
over \(\Z G\) requires at least three support terms. The
examples of Proposition~\ref{prop:det} have three support
terms for every \(n\).
\end{corollary}

\begin{proof}
A nonzero monomial has determinant the absolute value of
its integer coefficient. Multiplying a binomial by a group
unit preserves the determinant and gives \(c+dg\) with
\(g\neq1\) and \(c,d\in\Z\setminus\{0\}\). The subgroup
\(\langle g\rangle\) is infinite cyclic. Apply
Lemma~\ref{lem:overgroup} and the one-variable Jensen
formula to get \(\Delta_G(c+dg)=\max\{|c|,|d|\}\).
Thus all positive logarithms in these cases are at
least \(\log 2\).
\end{proof}

\section{A fixed residually \texorpdfstring{\(p\)}{p} group}\label{sec:group}

Let \(p\) be a prime. Put \(E=\bigoplus_{i\in\Z}\Z e_i\),
written additively, and
\[
            W=E\rtimes\langle s\rangle,\qquad
            s e_i s^{-1}=e_{i+1}.
\]
For \(i\ne0\) let \(d_i=p^{v_p(i)}\), where \(v_p(i)\) is
the valuation of \(|i|\). Define
\[
      C=\bigoplus_{i\ne0}d_i\Z e_i\leq E,\qquad X=W/C .
\]
Here \(W/C\) denotes the set of left cosets, with the left
translation action of \(W\). Let \(B=\bigoplus_{x\in X}\Z b_x\)
with \(W\) permuting the displayed basis, and set
\begin{equation}\label{eq:gamma-p}
                         \Gamma_p=B\rtimes W.
\end{equation}
We use multiplicative notation for elements of \(B\) in the
group ring, and \(b=b_C\).

\begin{lemma}\label{lem:residual-p}
The group \(\Gamma_p\) is generated by \(b,e_0,s\), is
torsion-free and solvable of derived length at most three,
and is residually \(p\). For \(r\geq1\), the assignment
\(x_0\mapsto b,\ t\mapsto t_r=e_{p^r}\) embeds \(H_{p^r}\)
in \(\Gamma_p\).
\end{lemma}

\begin{proof}
The elements \(e_0,s\) generate \(W\). The conjugates
of \(b\) by \(W\) give the entire basis of \(B\).
The successive factors \(B,E,\langle s\rangle\) are
torsion-free abelian. An element of finite order has
trivial image in each successive quotient, which proves
torsion-freeness. The same series proves the assertion on
derived length.

For \(t_r=e_{p^r}\), its coset orbit at \(C\) has length
exactly \(p^r\). In fact \(t_r^k C=C\) is equivalent to
\(k e_{p^r}\in C\), which holds exactly for \(p^r\mid k\).
The conjugates \(t_r^j b t_r^{-j}\) for \(0\leq j<p^r\)
are therefore distinct basis vectors of \(B\) and are
permuted cyclically by \(t_r\). Since the image of \(t_r\)
in \(W\) has infinite order, \(\langle t_r\rangle\) intersects
the subgroup generated by these basis vectors trivially.
The resulting subgroup has the presentation
\eqref{eq:block-group}.

It remains to show residual \(p\)-finiteness. For \(k\geq1\)
let
\[
 W_k=(\Z/p^k\Z)^{\Z/p^k\Z}\rtimes(\Z/p^k\Z),
\]
where the last factor shifts the coordinate labels. The
homomorphism \(\pi_k:W\to W_k\) folds the indices modulo
\(p^k\), adds the folded coefficients modulo \(p^k\), and
reduces the exponent of \(s\) modulo \(p^k\). Folding
intertwines the shifts, so this is a group homomorphism.
Every nonidentity element of \(W\) has nontrivial image
for all sufficiently large \(k\). For a base element,
its finitely many original indices are distinct modulo
\(p^k\) once \(k\) is large, and a nonzero coefficient
survives modulo \(p^k\).

Set \(C_k=\pi_k(C)\). For every \(w\in W\setminus C\),
we claim \(\pi_k(w)\notin C_k\) for all sufficiently large
\(k\). This follows from the shift coordinate when \(w\)
has nonzero shift exponent. Otherwise choose an index \(i\)
at which the base vector of \(w\) violates the defining
conditions of \(C\), and take \(k\) large enough to separate
the support indices. If \(i\neq0\), take \(k>v_p(i)\).
All integers congruent to \(i\bmod p^k\) then have the
same valuation as \(i\). Thus the coefficient of any
element of \(C_k\) at this residue lies in
\(d_i(\Z/p^k\Z)\), whereas the coefficient of \(\pi_k(w)\)
does not. If \(i=0\), the coefficient of any element of
\(C_k\) at residue zero is zero, since every contributing
index in \(C\) is a nonzero multiple of \(p^k\) and carries
a coefficient divisible by \(p^k\). The nonzero coefficient
of \(w\) at zero survives for large \(k\).

It follows that the quotient map of \(W\)-sets
\(X\to X_k=W_k/C_k\) distinguishes every prescribed finite
set of distinct cosets for all sufficiently large \(k\).
Indeed, distinct cosets \(vC,wC\) give \(v^{-1}w\notin C\)
and apply the preceding claim. Sum coefficients of \(B\)
over the fibers of this map and reduce modulo \(p^k\).
By equivariance the construction gives a homomorphism
\[
        \Gamma_p\longrightarrow
             (\Z/p^k\Z)^{X_k}\rtimes W_k .
\]
The target is a finite \(p\)-group. An element projecting
nontrivially to \(W\) is eventually detected in the
second factor. For a nonzero element of \(B\), the finitely
many support cosets are eventually separated and at least
one nonzero coefficient survives in the first factor.
This is residual \(p\)-finiteness.
\end{proof}

By Lemmas~\ref{lem:overgroup} and \ref{lem:residual-p},
the \(f_r\) in Theorem~\ref{thm:fixed} are weak
isomorphisms with the determinants in
\eqref{eq:fixed-limit}. Solvability gives amenability,
so \eqref{eq:li-thom} gives their positive entropies and
their limit zero. This proves the negative answer to
Question~4.7 and the four equalities for \(\Gamma_p\).
Section~\ref{sec:principal} proves the claims about the
underlying compact groups and Haar actions.

A countable metabelian example containing
all the \(H_n\) is
\[
       \left(\bigoplus_{n\geq2}A_n\right)\rtimes\langle t\rangle,
\]
where \(t\) cyclically permutes the basis in each \(A_n\).
It is torsion-free and locally virtually abelian. Indeed
the supports of any finite set of elements meet only
finitely many blocks, and a common power of \(t\) acts
trivially on those blocks. The construction \eqref{eq:gamma-p}
obtains the small determinants within a finitely generated
group with prescribed residual prime.

\section{The principal actions on the infinite torus}\label{sec:principal}

\begin{proposition}\label{prop:torus}
If a countable group \(G\) contains \(H_n\), the compact
dual of \(\Z G/\Z G F_n\) is isomorphic as a group to
\(\T^\N\). The algebraic \(G\)-action on it with Haar
measure is Bernoulli.
\end{proposition}

\begin{proof}
First take \(G=H_n\). Write \(M_n=\Z H_n/\Z H_n F_n\)
and work over the commutative Laurent ring
\(\Z K_n=\Z[x_0^{\pm1},\ldots,x_{n-1}^{\pm1},u^{\pm1}]\),
where \(u=t^n\). The generators \(v_j\) are the classes
of the \(t^j\). Right multiplication by \(F_n\) gives
the relations
\[
  v_j=(1-x_j)v_{j+1}\quad(j<n-1),\qquad
  v_{n-1}=u(1-x_{n-1})v_0 .
\]
Each equation eliminates its left-hand generator with
coefficient one. Starting from the last equation and
going backward gives a single generator \(v_0\) with a
single relation \((1-uP)v_0=0\), where
\(P=\prod_j(1-x_j)\). Thus the module is the quotient
by the principal ideal \((1-uP)\). Equivalently,
\begin{equation}\label{eq:localization}
  M_n\simeq
  R_n=\Z[x_0^{\pm1},\ldots,x_{n-1}^{\pm1},P^{-1}],
        \qquad u\text{ acts by }P^{-1}.
\end{equation}
The isomorphism follows from the universal property of
localization, since the relation says that \(u\) is the
inverse of \(P\).

The additive structure in \eqref{eq:localization} can be
checked integrally. In one variable the ring
\(\Z[x^{\pm1},(1-x)^{-1}]\) has an additive basis
\[
     1,\quad x^j,\quad x^{-j},\quad (1-x)^{-j}
                 \qquad(j\geq1).
\]
For nonnegative \(a,b\), the ideals \((x^a)\) and
\(((1-x)^b)\) are comaximal in \(\Z[x]\). If \(a,b>0\),
expand \((x+(1-x))^{a+b-1}\) to see the comaximality.
Hence a fraction with denominator \(x^a(1-x)^b\) is
a sum of two fractions with the separate denominators.
Polynomial division over \(\Z\) by these polynomials,
whose leading coefficients are units, gives the stated
span. Taking principal parts at \(0\) and \(1\) and then
the polynomial part gives linear independence. Inverting
\(P\) inverts every factor \(1-x_j\). The ring \(R_n\) is
the tensor product over \(\Z\) of the \(n\) one-variable
rings, by their presentations as localizations. Tensoring
their bases shows \(R_n\) is free abelian of countably
infinite rank. Its compact dual is \(\T^\N\).

We next show that the \(K_n\)-action is Bernoulli. The
quotient \(R_n\) in \eqref{eq:localization} is a domain,
so the unique associated prime of \(M_n\) over
\(\Z K_n\) is \((1-uP)\). Indeed, every nonzero element
of \(R_n\) has zero annihilator in \(R_n\), and hence
has annihilator \((1-uP)\) in \(\Z K_n\). This prime
action has entropy
\[
    \int_{\T^{n+1}}\log|1-uP(z)|\,dm(z,u)
                     = n\log\Delta_{H_n}(F_n)>0 .
\]
Here one can apply \eqref{eq:li-thom} on \(K_n\) to
the scalar symbol \(1-uP\), whose zero set has measure
zero, and use \eqref{eq:integral}.
The associated-prime criterion of Lind, Schmidt and Ward
\cite[Theorem~6.5]{LindSchmidtWard} gives completely
positive entropy for the \(K_n\)-action. The theorem of
Rudolph and Schmidt \cite{RudolphSchmidt} makes this
algebraic \(\Z^{n+1}\)-action Bernoulli.

Let \(Y=\widehat M_n\). The nontrivial Bernoulli action
of \(K_n\) is essentially free. Each nonidentity element
of \(H_n\) has a nonidentity positive power in \(K_n\),
because \(K_n\) has finite index and \(H_n\) is torsion-free.
The fixed set of such an element is contained in that of its
power. Thus the \(H_n\)-action is essentially free as well.
Choose left coset representatives \(S\) for \(H_n/K_n\).
The co-induction of the \(K_n\)-action to \(H_n\) is the
action on \(Y^S\) with product Haar measure which, for
\(hs=s'k\) with \(k\in K_n\), moves coordinate \(y_s\)
to \(k y_s\) at \(s'\). This action is Bernoulli, since a
Bernoulli representation of the \(K_n\)-action reindexes
the coordinates into a single \(H_n\)-shift.
The map
\[
                     (y_s)_{s\in S}\longmapsto
                          \sum_{s\in S} s y_s
\]
is a continuous surjective homomorphism and carries product
Haar measure to Haar measure. It intertwines the \(H_n\)-actions,
since the contribution \(s'(k y_s)\) equals \(h(sy_s)\).
The sum is finite. The original \(H_n\)-action is consequently
an essentially free factor of a Bernoulli action of the
amenable group \(H_n\). The amenable Bernoulli factor
theorem \cite{OrnsteinWeiss,Hayes} gives Bernoullicity
of the original action.

For the general overgroup \(G\), the right \(\Z H_n\)-module
\(\Z G\) is free on left coset representatives. The isomorphism
\[
                 \Z G/\Z G F_n
                    \simeq \Z G\otimes_{\Z H_n} M_n
\]
follows by tensoring the presentation of \(M_n\). As an
abelian group this is a direct sum of copies of \(M_n\),
one for each left coset, and it is free of countably
infinite rank. Its dual action is the co-induction of
the \(H_n\)-action to \(G\). Co-induction of a Bernoulli
shift with base \(D\) gives the Bernoulli \(G\)-shift with
the same base, by writing the indices of \(D^G\) as
copies of \(H_n\) indexed by the left cosets. This also
applies at infinite index and proves the proposition.
\end{proof}

Taking \(G=\Gamma_p\) in Proposition~\ref{prop:torus}
completes Theorem~\ref{thm:fixed}.

\section{Groups containing periodic subgroups}\label{sec:classical}

\subsection{The Grigorchuk example}

Let \(\widetilde{\mathfrak G}\) denote the torsion-free group
of intermediate growth introduced by Grigorchuk
\cite[Section~5]{Grigorchuk}. Its quotient \(\mathfrak G\)
is the first Grigorchuk group, an infinite finitely generated
torsion \(2\)-group acting faithfully and level transitively
on the rooted binary tree.

\begin{proposition}\label{prop:gri}
The group \(\widetilde{\mathfrak G}\) contains \(H_{2^r}\)
for every \(r\geq1\).
\end{proposition}

\begin{proof}
Write \(\xi:\widetilde{\mathfrak G}\to\mathfrak G\) for
the quotient map and \(X\) for the \(\mathfrak G\)-orbit
of the ray \(1^\infty\). We use Bartholdi and Erschler's
description of the kernel \cite[Section~5.1, Lemma~5.7 and
its proof]{BartholdiErschler}. It has the form
\[
       N=\ker \xi=\langle z\rangle
                         \times\bigoplus_{x\in X} C_x,
           \qquad C_x\simeq\Z^3 .
\]
Here \(z\) is the central square of the root generator,
and the \(C_x\) are the conjugates of the subgroup at the
base ray. In the description of \cite{BartholdiErschler},
the stabilizer of the base ray in the quotient has
preimage centralizing the subgroup at that ray. Thus a
lift taking the base ray to \(x\) defines \(C_x\) by
conjugation, and conjugation by any \(t\) sends \(C_x\)
to \(C_{\xi(t)x}\). The root-generator exponent sum
\(\varepsilon:\widetilde{\mathfrak G}\to\Z\) is a
homomorphism with \(\varepsilon(z)=2\), and
\(\varepsilon(C_x)=0\) for every \(x\).

Since \(\mathfrak G\) acts faithfully on a rooted tree,
the actions on the finite levels give residual finiteness.
A finitely generated residually finite \(2\)-group of
bounded exponent is finite by the restricted Burnside
theorem \cite{Zelmanov}. Thus the element orders of
\(\mathfrak G\) are unbounded, and taking powers yields
an element \(g\) of order \(n=2^r\) for every \(r\).
The boundary orbit \(X\) is dense by level transitivity,
so the action of \(\mathfrak G\) on \(X\) is faithful.
If every \(g\)-orbit in \(X\) had size smaller than \(n\),
then \(g^{n/2}\) would fix all of \(X\). Hence some
\(x\in X\) has orbit of length \(n\).

Choose a lift \(t\) of \(g\) and multiply it by a
power of \(z\) so that \(\varepsilon(t)\neq0\).
Take \(a\neq1\) in \(C_x\). The conjugates
\(t^j a t^{-j}\) for \(0\leq j<n\) lie in distinct
direct summands of \(N\). They commute and freely
generate a free abelian group of rank \(n\).
Moreover \(t^n\in N\), and \(N\) is abelian, so
\(t^n a t^{-n}=a\). Thus \(t\) acts by the required
cycle. Its cyclic subgroup intersects the abelian
group just constructed trivially, as that abelian
group is in \(\ker\varepsilon\) and
\(\varepsilon(t)\ne0\). The resulting subgroup is \(H_n\).
\end{proof}

\subsection{Braids}

\begin{proposition}\label{prop:braids}
For every \(n\geq2\), the braid group \(B_{2n}\) contains
a copy of \(H_n\). Hence \(B_\infty\) and \(BV\) contain
\(H_n\) for every \(n\).
\end{proposition}

\begin{proof}
Place the \(2n\) punctures in \(n\) disjoint small disks,
each with two punctures. In the mapping class group
model for \(B_{2n}\), let \(a_j\) be the positive full
twist of the pair in the \(j\)-th disk. These twists
commute by disjointness of supports. They generate a free
abelian group \(A\) on the \(a_j\), since the linking
number for the \(j\)-th pair on this pure braid subgroup
detects just the exponent of \(a_j\).

Take the \(n\)-strand braid
\(\sigma_1\cdots\sigma_{n-1}\) and replace each
strand by a disk carrying two parallel strands. Such a
motion may be obtained by following the braid paths of
the centers with sufficiently small disks. Its braid
\(t\) cyclically permutes the disks, so it conjugates
their positive full twists by the same cycle, after
labeling them in that order. On the stabilizer of the
disk system, collapse each disk to one puncture. The
induced motion of the \(n\) disks gives a homomorphism
to \(B_n\), killing every \(a_j\) and sending \(t\) to
\(\sigma_1\cdots\sigma_{n-1}\). The latter has infinite
order because its exponent sum is \(n-1\).
Thus \(t\) has infinite order and no nonidentity
power of \(t\) is in \(A\). The subgroup generated
by \(A\) and \(t\) is \(H_n\).

The ordinary strand inclusions place the \(B_{2n}\) in
\(B_\infty\). In \(BV\), fixing a tree with \(2n\)
leaves and placing a braid between two copies of the
tree gives a subgroup isomorphic to \(B_{2n}\).
Expansion is cabling and is injective, as one can
forget all but one strand of each cabled strand.
We use the tree--braid construction of Brin
\cite{BrinOne,BrinTwo,BradyBurilloClearyStein}.
\end{proof}

The braid groups are torsion-free, and \(BV\) is
torsion-free and finitely presented
\cite{BrinTwo,Zaremsky}.
Propositions~\ref{prop:gri} and \ref{prop:braids},
together with Lemma~\ref{lem:overgroup}, prove
Theorem~\ref{thm:classical}.

\section{The entropy range}\label{sec:range}

We prove the following general form of
Theorem~\ref{thm:range}.

\begin{proposition}\label{prop:range}
Suppose that \(G\) is countable amenable and contains
\(H_n\) for unbounded \(n\). Then the entropies of
principal algebraic actions on \(\T^\N\) are dense
in \([0,\infty)\). Every \(h\in[0,\infty]\) is the
entropy of an algebraic \(G\)-action on \(\T^\N\)
which is mixing of all orders. At each positive
entropy the action can be chosen Bernoulli with
respect to Haar measure.
\end{proposition}

\subsection{Positive entropy}

Choose a sequence of embedded blocks with strictly
increasing size, and write \(f_r\) for the associated
three-term elements and \(h_r=\log\Delta_G(f_r)\).
Then \(h_r>0\) and \(h_r\to0\) by
Proposition~\ref{prop:det} and Lemma~\ref{lem:overgroup}.
Let \(R=\Z G\). For any \(m\geq2\), the sequence of
left \(R\)-modules
\begin{equation}\label{eq:powers}
  0\longrightarrow R/R f_r^{m-1}
    \xrightarrow{\;\cdot f_r\;} R/R f_r^m
    \longrightarrow R/R f_r\longrightarrow0
\end{equation}
is exact. For injectivity, \(a f_r=b f_r^m\) implies
\((a-b f_r^{m-1})f_r=0\), so \(a=b f_r^{m-1}\)
by injectivity of \(r_{f_r}\). The image is
\(R f_r/R f_r^m\), exactly the kernel of the last
map. The last term is free abelian by
Proposition~\ref{prop:torus}. Thus \eqref{eq:powers}
splits as abelian groups. By induction the compact
dual of \(R/R f_r^m\) is \(\T^\N\) for all \(m\geq1\).
The entropy addition formula
\cite[Section~3]{ChungThom} gives entropy \(m h_r\).
Since \(h_r\to0\), these positive integer multiples
give a dense set of entropies in \([0,\infty)\).

To realize a given finite \(h>0\) exactly, let
\(R_0=h\), and set
\[
      m_r=\left\lfloor R_{r-1}/h_r\right\rfloor,\qquad
      R_r=R_{r-1}-m_r h_r .
\]
Here \(0\leq R_r<h_r\), so \(h=\sum_r m_r h_r\).
Use the product of \(m_r\) copies of \(X_{f_r}\) for
each \(r\) with \(m_r>0\). This nonempty finite or
countable product of infinite tori is again \(\T^\N\).
Its entropy is the sum of the factor entropies.
Indeed, finite subproducts have additive entropy
and their dual modules exhaust the dual of the
countable product. Entropy is continuous on
these increasing unions
\cite[Proposition~3.2]{ChungThom}.
Countably many copies of one positive-entropy
factor give \(h=\infty\). By Proposition~\ref{prop:torus}
all these factors are Bernoulli under Haar measure,
and their product is Bernoulli with the product base.
Bernoulli shifts are mixing of all orders. The amenable
Bernoulli isomorphism theorem \cite{OrnsteinWeiss}
also identifies any Bernoulli \(G\)-shift of the same
entropy with the model just constructed.

\subsection{Zero entropy}

We first record how mixing behaves under co-induction.
For \(J\leq G\) and a discrete left \(\Z J\)-module \(M\),
suppose the algebraic action on \(\widehat M\) is mixing
of all orders. Then so is the dual of
\(\Z G\otimes_{\Z J}M\). To prove this, the Fourier
criterion for mixing of all orders says that for any
fixed list of nonzero characters \(m_1,\ldots,m_k\),
the relations
\(\sum_i g_i m_i=0\) eventually fail when all
\(g_i^{-1}g_j\) for \(i\ne j\) leave every finite set.
This follows by integrating products of characters.
Bounded measurable functions can be approximated in
\(L^1\) by continuous functions of uniformly bounded
norm, and continuous functions by character polynomials
in the uniform norm. These approximations extend the
character criterion to the mixing identities for
bounded measurable functions.
Use the direct sum description of the induced module
on the cosets \(G/J\). Each \(m_i\) has finite coset
support. If the Fourier relation held along a
separated sequence, pass to a subsequence for
which the pattern of equalities among the finitely
many translated support cosets is fixed. Project
onto the translated coset of a chosen nonzero
coordinate. For a representative \(v\) of this
coset, the projected equation has the form
\[
                    \sum_i h_i m'_i=0,\qquad
                    h_i=v^{-1}g_i s_i\in J ,
\]
with fixed nonzero \(m'_i\in M\) and fixed representatives
\(s_i\). Each contributing character occurs at most
once because multiplication by \(g_i\) sends distinct
cosets to distinct cosets. A single term cannot vanish.
For distinct terms,
\(h_i^{-1}h_j=s_i^{-1}g_i^{-1}g_j s_j\) leaves every
finite set of \(J\). Thus the equation contradicts
mixing of all orders on \(\widehat M\).

Choose \(J\simeq\Z^2\) in one of the blocks of \(G\).
It has infinite index in \(G\). Indeed, \(G\) also
contains a subgroup \(\Z^3\), and a finite-index
subgroup of \(\Z^3\) cannot embed in \(\Z^2\).
Let \(\theta\) be a root of the irreducible polynomial
\(x^3-3x+1\). On \(\Z[\theta]\), a free abelian group
of rank three, let the two generators of \(J\) act
by multiplication by \(\theta\) and \(1-\theta\).
Their norms are both \(-1\), so both act as
automorphisms of \(\Z[\theta]\). These units are
multiplicatively independent. At the real embedding
with \(\theta\in(-2,-1)\) both absolute values are
greater than one, while at the embedding with
\(\theta\in(1,2)\) the first is greater than one
and the second is less than one. A relation
\(\theta^u(1-\theta)^v=1\) with nonzero exponents would
require opposite signs of \(u,v\) at the first
embedding and equal signs at the second. If one
exponent is zero, the first embedding forces
the other to be zero as well.

Given two nonzero characters in the domain
\(\Z[\theta]\), multiplicative independence shows
that at most one element of \(J\) carries one to the
other. Thus the dual action on \(\T^3\) is mixing.
By the theorem of Schmidt and Ward \cite{SchmidtWard}
it is mixing of all orders.
It has zero \(J\)-entropy. Choose a common bound
\(L>1\) on the Lipschitz constants of the two torus
automorphisms and their inverses. For the square
\(F_N=[-N,N]^2\cap\Z^2\) all acting maps have
Lipschitz constant at most \(L^{2N}\).
For any fixed \(\epsilon>0\), a net of mesh
\(\epsilon L^{-2N}\) in \(\T^3\) spans the
corresponding dynamical metric at scale
\(\epsilon\). Its logarithmic size is
\(O_\epsilon(N)\), which is \(o(|F_N|)\).
The Følner formula for topological entropy gives
zero, and Haar entropy is zero as well.

Co-induce this action to \(G\). Its underlying group
is \((\T^3)^{G/J}\simeq\T^\N\). Co-induction preserves
entropy for countable amenable groups
\cite{DooleyZhang}, so the \(G\)-action has zero
entropy. It is mixing of all orders by the argument
above. This completes Proposition~\ref{prop:range}.
The groups \(\Gamma_p\) and \(\widetilde{\mathfrak G}\)
satisfy its hypotheses, the latter by
Proposition~\ref{prop:gri} and subexponential growth.
This proves Theorem~\ref{thm:range}.

\section*{AI use disclosure}

OpenAI's Codex was used to develop parts of the mathematical
argument, audit the proofs and references, and draft and
revise the manuscript.

\end{document}